\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.1in]{geometry}

\newtheoremstyle{named}{}{}{\itshape}{}{\bfseries}{.}{ }{\thmnote{#3}}
\newtheoremstyle{namedup}{}{}{\normalfont}{}{\bfseries}{.}{ }{\thmnote{#3}}
\theoremstyle{named}
\newtheorem*{named}{Statement}
\theoremstyle{namedup}

\setlist{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]

\title[Projective diameter rigidity]{Projective diameter rigidity: spectral-frame parity, sharp continuous compression across division algebras, and rigidity}
\author{Thomas Shanahan}
\address{Independent}
\thanks{ORCID \href{https://orcid.org/0009-0002-8914-5603}{0009-0002-8914-5603}. AI systems contributed to this work, as described under ``Related work, verification and disclosure''. Programs: \href{https://github.com/tee-20190/projective-diameter-rigidity}{github.com/tee-20190/projective-diameter-rigidity}.}
\date{3 January 2027}
\hypersetup{pdftitle={Projective diameter rigidity: spectral-frame parity, sharp continuous compression across division algebras, and rigidity},pdfauthor={Thomas Shanahan}}

\begin{document}

\begin{abstract}
We study continuous maps that take orthogonal projective points to pairs at the positive diameter of the image. In the real, complex, quaternionic and Cayley cases the least Euclidean target dimension is the dimension $D$ of the trace-zero part of the associated Hermitian Jordan algebra. The proof uses a parity argument on unordered spectral frames. It allows arbitrary continuous maps, including noninjective ones. In dimension $D-1$ the best possible minimum orthogonal distance relative to the diameter is exactly the value obtained by a single orthogonal projection. This gives an explicit gap uniform in the target dimension below $D$. At dimension $D$, a spherical image in rank at least three is congruent after rescaling to the centered projector image, with its prescribed parametrization. No spherical hypothesis is needed for the dimension or compression theorems.

For real projective space, the dimension threshold $D$ was proved independently by Tolmachev \cite{Tol2026} and by mingyu \cite{Min2026}, answering a problem of Kalai \cite{Kal2015}, the spherical radius was proved by Tolmachev, and the real nonexpansive compression bound $\kappa_n$ appeared in \cite{TM1778}; our frame-parity method delivers the sharp compression barrier $\kappa_n$ for arbitrary continuous maps across all four division algebras ($\mathbb R, \mathbb C, \mathbb H, \mathbb O$) together with the labelled congruence in Theorem~B and local analytic rigidity (Proposition~4.3). In Sections~7--8 we also give an application to $\mathbb{CP}^2$ and $\mathrm{SU}(3)$ orbits in $\mathbb R^8$: we improve the explicit cyclic Hesse nine-piece overlap margin to $>1/10$ and prove that every regular $\mathrm{SU}(3)$ orbit has exact Borsuk number eight, while recalling the prior value $b(\mathbb{CP}^2)=9$ (\cite{Acp2026}, \cite{Kan2026}, \cite{Li2026}, \cite{Kol2026}, with the upper bound also in \cite{Ner2026} and \cite{Tor2026}) and the prior nine-piece union theorem of Kravatskiy \cite{Kra2026}. None of these results resolves the general eight-dimensional Borsuk problem.
\end{abstract}

\maketitle

\section*{Principal statements}

Let $n=k+1$, let $\beta$ be the real dimension of the division algebra and let $J$ be the corresponding real vector space of Hermitian matrices. Use the real trace form $\langle A,B\rangle=\operatorname{Re}\operatorname{tr}(AB)$ and $A\circ B=(AB+BA)/2$. The points $X$ are the trace-one idempotents. Two points are orthogonal if their trace inner product is zero. Put $J_0=I^\perp$ and
\[
D=\dim J_0=n-1+\beta\binom n2,\qquad
a=\lfloor n/2\rfloor,\quad b=\lceil n/2\rceil,\quad
\kappa_n=1-\frac12\left(\frac1a+\frac1b\right).
\]

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Space & Rank $n$ & $\beta$ & Minimum dimension $D$ \\
\midrule
$\mathbb{RP}^{k}$ & $k+1$ & 1 & $k(k+3)/2$ \\
$\mathbb{CP}^{k}$ & $k+1$ & 2 & $k(k+2)$ \\
$\mathbb{HP}^{k}$ & $k+1$ & 4 & $k(2k+3)$ \\
$\mathbb{OP}^{2}$ & 3 & 8 & 26 \\
\bottomrule
\end{tabular}
\end{center}

We take $k\ge1$ for the three associative families. There is no assertion here about octonionic projective spaces in arbitrary dimension. A round $d$-sphere with antipodal contacts has minimum dimension $d+1$ by the ordinary Borsuk--Ulam theorem, directly from the odd difference of the two images. This includes the projective-line cases.

For a continuous map $f:X\to\mathbb R^m$ with diameter $\Delta>0$, define
\[
\rho(f)=\min_{P\perp Q}\|f(P)-f(Q)\|/\Delta.
\]

\begin{named}[{Theorem~A}]
If $m<D$, then $\rho(f)^2\le\kappa_n$. The bound is attained at $m=D-1$ by a singular affine map. The same bound holds for an affine map into any Euclidean space whenever its linear part has a nonzero kernel on $J_0$. The condition $\rho(f)=1$ is achievable precisely when $m\ge D$.
\end{named}

\begin{named}[{Theorem~B}]
Let $m=D$, $\rho(f)=1$, and suppose the image lies on a sphere. Its radius is $\Delta\sqrt{(n-1)/(2n)}$. If $n\ge3$, there is a linear isometry $U:J_0\to\mathbb R^D$ and a center $c$ such that
\[
f(P)=c+\frac{\Delta}{\sqrt2}U(P-I/n).
\]
In particular, the result preserves the metric of every labelled pair. The unrestricted nonspherical case in ranks at least three remains open here.
\end{named}

\begin{named}[{Theorem~C (applications in $\mathbb R^8$; prior work is credited in Section~8)}]
For the normalized projector metric on $\mathbb{CP}^2$ there is an explicit cyclic nine-set compact cover with pairwise overlap $>1/10$, hence each diameter strictly below $\sqrt{99}/10$ (improving the guaranteed overlap margins of \cite{Acp2026} ($1/20$, and $13/250$ by its Proposition~5), \cite{Tor2026} ($1/101$), \cite{Ner2026} ($1/600$) and \cite{Li2026} ($1/20000$)). Every regular $\mathrm{SU}(3)$ conjugation orbit in $J_0=\mathrm{Herm}_3^0(\mathbb C)$ has exact Borsuk number eight. For completeness we also include a self-contained proof of the known bounds $b(\mathbb{CP}^2)=9$ (\cite{Acp2026}, \cite{Kan2026}, \cite{Li2026}, \cite{Kol2026}, with the upper bound also in \cite{Ner2026} and \cite{Tor2026}), $b=9$ for repeated-eigenvalue nonscalar orbits \cite{Li2026}, and $b\le 9$ for arbitrary bounded positive-diameter unions of full $\mathrm{SU}(3)$ orbits (first proved in \cite{Kra2026}).
\end{named}

Sections~1--4 prove Theorems~A and B and Proposition~4.3. Sections~5--6 give finite interpolation results and the Grassmannian extension. Sections~7--8 present the $\mathbb{CP}^2$ and $\mathrm{SU}(3)$ orbit applications (Theorem~C) together with detailed prior-work attribution. The only external topological tools needed for the main parity proof are routine smooth approximation, the regular level-set theorem, Sard's theorem, and parity of the boundary of a compact one-manifold. Neither Tolmachev's real-projective proof \cite{Tol2026} nor any numerical screen is assumed.

\section{Spectral preliminaries}

A \textbf{frame} is an ordered list of $n$ pairwise orthogonal points of $X$ summing to $I$. In the associative cases a point is a rank-one orthogonal projector $uu^*$ and a frame consists of the projectors of an orthonormal basis. In the exceptional case use the idempotent model of the Cayley plane. We give the relevant spectral details so that a nonexistent associative octonionic matrix calculus is never needed.

\subsection{Orthogonal diagonalization}

Over the reals and complexes use the self-adjoint spectral theorem. Over the quaternions one can maximize the real Rayleigh quotient on the unit sphere. The real first variation gives $Au=u\lambda$ for real $\lambda$. The quaternionic orthogonal complement is invariant by self-adjointness. Induction supplies a unitary diagonalization. In all three cases conjugation by these isometries preserves the trace inner product and Jordan product.

For the Albert algebra use Hermitian matrices with diagonal $d_1,d_2,d_3$ and cyclic entries $x=A_{12},y=A_{23},z=A_{31}$. The standard octonion identities used below are multiplicativity of norm, conjugation, alternativity, the real-part associativity $\operatorname{Re}((xy)z)=\operatorname{Re}(x(yz))$, cyclic invariance of this real part, and the Moufang identity $(ux)(yu)=u(xy)u$. They follow from the normed alternative algebra identities. In particular multiplication by a unit has inverse and Euclidean adjoint given on the same side by its conjugate.

The product is determined by its trace metric and the cubic $A\mapsto\langle A\circ A,A\rangle$. Indeed $\langle A\circ B,C\rangle$ is symmetric in the three variables by real-part associativity and cyclicity, so polarization recovers the trilinear form. In coordinates the cubic is
\[
\sum d_i^3+3(d_1+d_2)|x|^2+3(d_2+d_3)|y|^2+
3(d_3+d_1)|z|^2+6\operatorname{Re}((xy)z).
\]
Consequently, with the diagonal fixed, the transformation
\[
(x,y,z)\longmapsto(ux,yu,\bar u z\bar u),\qquad |u|=1,
\]
is a Jordan automorphism. The first two new entries multiply to $u(xy)u$ and the real pairing with the third is unchanged, since $\bar u z\bar u$ is the inverse adjoint action for the real bilinear pairing $\operatorname{Re}(wz)$. More explicitly $\operatorname{Re}((u w u)t)=\operatorname{Re}(w(utu))$ by cyclicity and real-part associativity, and $u(\bar u z\bar u)u=z$ by alternativity. Real orthogonal conjugations are also automorphisms, since the real entries associate with every entry.

On the compact closure of the orbit under the group of these linear isometries maximize the sum of squared diagonal entries. More precisely take the closure of the group inside the orthogonal group, so every maximizer is the image under an automorphism. If a cyclic entry is nonzero, permute it to position 12 and use $u=\bar x/|x|$ to make it real. A real rotation diagonalizing that $2\times2$ block increases the sum by $2|x|^2$, a contradiction. Thus every element is diagonalizable by these automorphisms. The same proof diagonalizes a lower $2\times2$ compression while fixing the first coordinate projector, using the appropriate cyclic relabelling of the phase transformation.

\subsection{Idempotents, frames and pairs}

After diagonalizing an idempotent its entries are 0 or 1. Its trace counts the ones. Every diagonal entry of an arbitrary idempotent $Q$ satisfies
\[
Q_{ii}=(Q^2)_{ii}=\sum_j |Q_{ij}|^2.
\]
Therefore its diagonal entries are nonnegative and a zero entry kills the entire row and column. Diagonalize $P$ first. It follows that $0\le\langle P,Q\rangle\le1$ for points, with zero exactly when $P\circ Q=0$. Orthogonal points can be completed to a frame by diagonalizing the remaining block. An orthogonal list of $n$ points sums to $I$, also seen by taking the squared norm of its difference from $I$.

In the exceptional case any two points can be placed in the real $3\times3$ symmetric subalgebra by one automorphism. Fix the first point at $E_{11}$ and diagonalize the lower block of the second. In the 23 entry of $Q^2=Q$ the remaining product is $Q_{21}Q_{13}=0$. The octonions have no zero divisors. Hence at most one of the two off-diagonal entries at the first row is nonzero. Make it real by the phase operation. For the associative cases, choose a unit representative of the second line with first component real, then rotate its remaining components into a single real coordinate. Thus in every rank $n\ge3$ a pair lies in a real projective plane whose orthogonal triples extend by a fixed orthogonal complement.

The spectral expansion is $A=\sum_i\lambda_i P_i$ in a frame. Jordan powers are computed recursively, and satisfy $A^j=\sum_i\lambda_i^jP_i$. Power sums determine the eigenvalue multiset by Newton's identities. For a simple spectrum the ordered idempotents are recovered from the Lagrange polynomials of the eigenvalues evaluated by these powers. This proves uniqueness up to permutation and smooth local recovery near a simple spectrum, since simple real roots vary smoothly.

\subsection{The frame manifold}

Fix strictly increasing real numbers $d_i$. The level set
\[
\operatorname{tr}(A^j)=\sum_i d_i^j,\quad 1\le j\le n
\]
in $J$ is precisely the set of matrices with that spectrum. At each point the differentials in the directions $P_i$ have matrix $(j\,d_i^{\,j-1})_{j,i}$, invertible by Vandermonde. The level set is smooth without boundary and compact by the squared norm constraint. The correspondence $(P_i)\mapsto\sum_i d_i P_i$ has smooth polynomial inverse as above. This realizes the space $\mathcal F$ of ordered frames as a closed smooth manifold of dimension
\[
\dim \mathcal F=\dim J-n=D+1-n.
\]
The permutation action on frames is smooth and free.

\section{A parity theorem for spectral frames}

\begin{named}[{Lemma~2.1 (odd maps over a double cover)}]
Let $\widetilde M\to M$ be a smooth double cover of a compact boundaryless smooth $s$-manifold. Suppose one smooth odd map $\widetilde M\to\mathbb R^s$ has an odd number of zero orbits, all regular. Every continuous odd map to $\mathbb R^s$ has a zero.
\end{named}

\begin{proof}
An odd map is a section of the direct sum of $s$ copies of the associated sign line bundle. If a zero-free continuous section exists, smooth it to a zero-free section by local approximation and partition of unity, using the strictly positive minimum of its norm. Interpolate between the two smooth sections, constant on collars of the ends. Perturb inside the cylinder to make the section transverse to zero while keeping the ends fixed. For clarity, finitely many local frame sections times bump functions span each fiber on a compact middle region. Add them with independent real parameters. Where these span, the universal section is a submersion in the parameters. On the end collars transversality persists for sufficiently small perturbations, by compactness. Apply Sard to the projection of the universal zero set to parameter space to obtain regular parameters arbitrarily close to zero. The resulting zero set in the cylinder is a compact one-manifold with just the original odd number of boundary points. Every compact one-manifold has an even number of boundary points. This contradiction proves the lemma.
\end{proof}

\begin{named}[{Theorem~2.2 (two frame dependences)}]
For any continuous $f$ on the points, the following hold.

\begin{enumerate}
\item If the target dimension is at most $D-1$, some frame has affinely dependent images.
\item If the target dimension is at most $D$, some frame has linearly dependent images. In particular this applies to $f-c$ for any fixed center $c$.
\end{enumerate}
\end{named}

\begin{proof}
Work simultaneously with coefficient space $W=\{\lambda\in\mathbb R^n:\sum\lambda_i=0\}$ and spectral space $V=J_0$, or with $W=\mathbb R^n$ and $V=J$. Form the smooth quotient
\[
\widetilde M=(\mathcal F\times S(W))/\mathfrak S_n,
\qquad M=\widetilde M/\{\lambda\sim-\lambda\}.
\]
Simultaneously permute the frame and coefficients. The frame factor makes the first action free even with repeated coefficients. The sign action on the quotient is free since fixing a frame term by term forces the identity permutation. Thus $M$ is closed, of dimension
\[
s=(\dim J-n)+\dim W-1=\dim V-1.
\]
The spectral map $L=\sum_i\lambda_iP_i$ has unit norm. Choose a unit simple-spectrum element $H\in V$. Orthogonal projection of $L$ to $H^\perp\cap V$ is an odd map to an $s$-space. Its zeros require $L=\pm H$. There is exactly one zero orbit after the two quotients, by simple-spectrum uniqueness. It is regular because the spectral map has a smooth local inverse there, and projection on the tangent space at either pole is invertible.

For a proposed $f$ pad the target with zero coordinates up to $s$ and apply Lemma~2.1 to $\sum_i\lambda_i f(P_i)$. This map is continuous and odd on the same cover. Its zero is the required nontrivial dependence, with the sum-zero condition precisely in case 1.
\end{proof}

The finite-dimensional parameter is a whole orthogonal frame with real signed coefficients. There is no choice of phases of individual vectors. (For a related mod-2 degree argument using one free zero orbit of signed eigenbases of a simple-spectrum operator in a different geometric setting, see Musin \cite{Mus2026}.) The same parity proof applies to any spectral model with these frame dimension, smoothness, and simple-spectrum properties.

\section{The sharp quantitative obstruction}

\subsection{A finite metric lemma}

Suppose $p_1,\ldots,p_n$ have diameter at most $\Delta$ and are affinely dependent. Separate the positive and negative coefficients of a dependence, normalizing both sides to probability vectors $\alpha,\gamma$ on disjoint supports of sizes $r,s$. The laws have a common barycenter. For independent draws $U,V$ from these laws and independent copies $U',V'$,
\[
\begin{aligned}
\mathbb E\|U-V\|^2
&=\tfrac12\big(\mathbb E\|U-U'\|^2+\mathbb E\|V-V'\|^2\big)\\
&\le\Delta^2\left(1-\tfrac12(\|\alpha\|_2^2+\|\gamma\|_2^2)\right)\\
&\le\Delta^2\left(1-\tfrac12(1/r+1/s)\right)\le\kappa_n\Delta^2 .
\end{aligned}
\]
The equality is the variance identity. The last step uses $r+s\le n$, since enlarging a support decreases its reciprocal and the product at fixed sum is maximized by a balanced split. Some cross pair satisfies the bound. If $\Delta>0$ and every distinct pair has squared distance at least $\kappa_n\Delta^2$, equality forces $r+s=n$, the balanced sizes, uniform weights, all within-part distances $\Delta$ and all cross distances $\sqrt{\kappa_n}\Delta$. For $n=2$ this simply forces coincident points.

\subsection{\texorpdfstring{Proof of Theorem~A}{Proof of Theorem A}}

Apply Theorem~2.2(1) and the finite lemma. For a singular affine map the same dependence follows directly by diagonalizing a nonzero traceless kernel element $H=\sum\lambda_iP_i$. In the full space $J_0$ the centered map $(P-I/n)/\sqrt2$ has squared distance $1-\langle P,Q\rangle$.

To attain equality one dimension lower, project orthogonally away from the diagonal element $H$ with $a$ entries $1/a$ and $b$ entries $-1/b$. Put $h=1/a+1/b$. Then $\|H\|^2=h$ and the full range of $\langle P,H\rangle$ has length $h$ by diagonal nonnegativity. The unscaled difference $P-Q$ loses at most $h$ in squared norm, with equality on opposite coordinate blocks. The orthogonal lines given by the normalized sum and difference of one coordinate from each block lose nothing. This proves the sharp claim, including the diameter normalization.\qed

\begin{named}[{Corollary~3.3}]
For every $1\le m<D$, every continuous positive-diameter map $f:X\to\mathbb R^m$ satisfies the uniform compression shortfall $1-\rho(f)\ge \eta_{k,m}:=1-\sqrt{\kappa_n}$, which is optimal at $m=D-1$. No regularity or common modulus of continuity is required across a sequence of maps; this also yields a gap when the limiting diameter has only an upper bound, by applying the estimate at each finite stage. Separately, fix $m$ and $R>\sqrt{(n-1)/(2n)}$: if a sequence of continuous maps $f_j:X\to\mathbb R^m$ (with no diameter hypothesis) maps $X$ into spheres of radius $R$ (with centers $c_j\in\mathbb R^m$ free to vary) such that $\|f_j(P)-f_j(Q)\|\to 1$ uniformly over all orthogonal pairs $P\perp Q$, then $m\ge D+1$. Indeed Theorem~2.2(2) produces a singular frame Gram matrix in dimension at most $D$. The centered norms equal $R$ and all distances within a frame tend to $1$, so these matrices converge to one with eigenvalues $1/2$ on the sum-zero space and $nR^2-(n-1)/2>0$ on the constant line. This contradicts singularity. It is not enough that the smallest orthogonal distance tends to $1$. For $X=\mathbb{RP}^1$, where $D=2$, and every such $R$, a map of degree one onto a circle of radius $R$ in $\mathbb R^2$ can have smallest orthogonal distance exactly $1$. Appending a constant coordinate realizes the radius in $D+1$.
\end{named}

\subsection{A nonlinear family and its complete distortion curve}

Here $n=3,4$ over the reals. The formula also works for the corresponding complex and quaternionic spaces. Let $F$ be the normalized projected example in Section~3.2, $p$ the mass of $P$ on the first block, and for $0\le t\le4$ put
\[
F_t(P)=(1-tp(1-p))F(P).
\]
The factor lies in $[0,1]$. Since zero is the average of the coordinate images, the deformed image lies in the old convex hull and has diameter at most one. Two coordinate axes of the block of size at least two retain distance one. For $t>0$ this is genuinely non-affine. On a real coordinate circle mixing the blocks the cross entry contains a nonzero sixth harmonic, whereas any affine function of a projector uses harmonics only up to order two.

\begin{named}[{Proposition~3.4}]
For this entire family
\[
\rho(F_t)^2=\min\{\kappa_n,(1-t/4)^2\}.
\]
\end{named}

\begin{proof}
Opposite coordinate blocks and the sum/difference test pair give the two upper bounds. For an arbitrary orthogonal pair with block masses $p,q$, write $x=2p-1$, $y=2q-1$, $c=1-t/4$, $s=c+(1-c)x^2$, $u=c+(1-c)y^2$. Subtracting the two block means is exactly the projector defining $F$ on the trace-one slice. The squared distance is
\[
L=\frac{s^2+u^2}{2}
-\frac12\left(\frac{(sp-uq)^2}{a}+
\frac{(s(1-p)-u(1-q))^2}{b}\right).
\]
Equivalently, with $h=1/a+1/b$, $\delta=1/a-1/b$, $Z=sx-uy$,
\[
L=\frac{s^2+u^2}2-\frac h8\big((s-u)^2+Z^2\big)-\frac{\delta}{4}(s-u)Z.
\]
For $n=4$ the last term vanishes. For $n=3$, $p+q\le1$ by the one-dimensional first block and orthogonality. Thus $x+y\le0$ and $(s-u)Z\le0$ by monotonicity of $x\mapsto sx$.

It suffices to prove the lower bound at $c=\sqrt{\kappa_n}\ge1/2$. In fact the coefficients of $s^2,u^2,su$ in the first display are nonnegative. For larger $c$, both factors increase. For smaller positive $c$, the factors divided by $c$ increase as $c$ decreases, so use the same comparison for $L/c^2$. The case $c=0$ is immediate.

For $c\ge1/2$ we have $|sx+uy|\ge|s-u|$. Factor $x+y$ from both expressions and use
\[
c+(1-c)(x^2-xy+y^2)\ge (1-c)|x-y|,
\]
which follows from $x^2-xy+y^2\ge3(x-y)^2/4$ and $1+3z^2/4\ge |z|$. It follows that
\[
L\ge\tfrac12\left[s^2(1-hx^2/2)+u^2(1-hy^2/2)\right].
\]
At the critical $c$ each summand inside brackets is at least $\kappa_n$. The logarithm of $(c+(1-c)v)^2(1-hv/2)$ is concave on $[0,1]$ and both endpoint values of the product are $\kappa_n$. This completes the proof.
\end{proof}

\textbf{Independent finite screen.} The programs in \texttt{code/\allowbreak{}geometry/} took every primitive integer line of coordinate height at most four, modulo sign, and $t=j/16$ for $0\le j\le64$. They compared every orthogonal pair. One route evaluated scalar polynomials by block masses. The other used signed permutation orbits and explicit integer matrix coordinates. Both matched every exact minimum. The proof above supplies the continuum conclusion.

\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Domain and target & Rays & Orthogonal pairs & Block-mass pairs & Best $\rho^2$ & Last maximizing $t$ \\
\midrule
$\mathbb{RP}^2\to\mathbb R^4$ & 289 & 1,326 & 180 & $1/4$ & $2$ \\
$\mathbb{RP}^3\to\mathbb R^8$ & 2,928 & 123,568 & 2,807 & $1/2$ & $9/8$ \\
\bottomrule
\end{tabular}
\end{center}

The exact last parameter in the second row without the grid is $4-2\sqrt2$. These flexible examples live \textbf{one dimension below} the lossless wall. They do not settle lossless nonspherical rigidity.

\section{Rigidity at the dimension threshold}

\subsection{Spherical images}

Translate the sphere center to zero and scale to $\Delta=1$. On every frame the image Gram matrix is
\[
G=\tfrac12 I_n+(R^2-\tfrac12)\mathbf1\mathbf1^\top .
\]
At least one such frame is linearly dependent by Theorem~2.2(2). The Gram matrix is the same on every frame. Its single possible zero eigenvalue forces $R^2=(n-1)/(2n)$, and the image vectors sum to zero on every frame.

Fix $P$ and set $g(Q)=1-\|f(P)-f(Q)\|^2$. This continuous nonnegative function sums to one on every frame, equals one at $P$ and vanishes on $P^\perp$. By Section~1.2 it suffices to treat a real projective plane containing $P,Q$. The remaining frame entries are orthogonal to $P$ and contribute zero.

Here is a direct proof on that plane. Use a unit sphere of representatives with $P$ at the north pole. If $x=(\sin\theta\cos\phi,\sin\theta\sin\phi,\cos\theta)$ and $z=(-\sin\phi,\cos\phi,0)$ then $g(z)=0$. Every line $y$ in their span satisfies $g(y)\le g(x)$ by completing two orthogonal pairs with the same third line and using nonnegativity. For a small azimuthal step $\varepsilon$, choose $y$ of azimuth $\phi+\varepsilon$ and $\tan\theta'=\tan\theta/\cos\varepsilon$. This is in the span of $x,z$. Iterating $N$ steps of $\varepsilon=\alpha/N$ gives total azimuth $\alpha$ with tangent multiplied by $\cos(\alpha/N)^{-N}\to1$. Continuity and the reverse walk show that $g$ is constant at fixed latitude. The pole and equator were already settled.

Write the value as $G_0(\cos^2\theta)$. Every triple of nonnegative numbers summing to one is the list of squared north components of an orthonormal triple, by completing a unit row. Comparing $(v,w,1-v-w)$ with $(v+w,0,1-v-w)$ shows additivity on the unit interval. Continuity and $G_0(1)=1$ give $G_0(v)=v$. Thus $g(Q)=\langle P,Q\rangle$ on all of $X$.

The centered projector and image Gram kernels now agree after scaling. A correspondence between spanning families with identical Gram kernels extends linearly and isometrically, since every finite linear dependence has squared norm zero on both sides. The centered projectors span $J_0$ by spectral decomposition. (Note that $g$ is a continuous frame function with $g(P)=1$, so the core step above is the pure-state case of Gleason's theorem \cite{Gle1957}, proved here by the elementary latitude walk of Cooke, Keane and Moran \cite{CKM1985}.) This proves Theorem~B.\qed

For rank two, a noncircular example in the real plane is obtained from a smooth support function $s(\theta)=1/2+\epsilon\cos(3\theta)$ with $0<|\epsilon|<1/16$. Write $u=(\cos\theta,\sin\theta)$ and let $v=u'$. The curve $p=su+s'v$ has $p'=(s+s'')v$ and $s+s''>0$. The derivative of $\langle p(\theta),u(\phi)\rangle$ has the sign of $\sin(\phi-\theta)$, so its maximum is at $\theta=\phi$. The width is $s(\phi)+s(\phi+\pi)=1$, bounding every chord. Opposite parameters yield $p(\theta)-p(\theta+\pi)=u(\theta)$. Double the line angle of $\mathbb{RP}^1$ to get the prescribed realization. Its support function rules out a translated circle.

\subsection{No analytic flex through the real standard realization}

We record a local result that does not assume spherical images. Let $n\ge3$, write $P_x=xx^\top$ for unit $x$, and use the unscaled map $f_0=P_x-I/n$ in $\mathrm{Sym}_n^0$. Fix the diameter at $\sqrt2$ by scaling.

\begin{named}[{Proposition~4.3}]
A curve of contact-preserving diameter realizations through $f_0$, differentiable at zero as a curve of $C^1$ maps, has velocity equal to an ambient infinitesimal rigid motion. A real-analytic curve in this function space consists locally of congruent copies of $f_0$.
\end{named}

\begin{proof}
Let $v(x)$ be the even velocity. Define
\[
g(x,y)=\langle P_x-P_y,v(x)-v(y)\rangle.
\]
On orthogonal pairs $g$ and its entire differential in the two sphere variables vanish. The first assertion follows by differentiating the fixed contact distance. For the second, the squared distance has a maximum there for every parameter, so its spatial differential vanishes before differentiating in the parameter. These are linear, orthogonally invariant constraints on $v$.

We first reduce to even polynomial velocities satisfying the same constraints. Average the fields $Q^\top v(Qx)Q$ over the compact orthogonal group with normalized Haar density proportional to $(1+\operatorname{tr}(Q)/n)^j$. These averages satisfy the constraints and converge uniformly to $v$, since the weight has a unique maximum at $I$ and the mass outside each neighborhood tends to zero by comparing two nested level sets. Each average is polynomial on the unit sphere. Indeed set $x=B e_1$ and substitute $C=QB$ in the integral. The result is polynomial in $B$ since $v(Ce_1)$ is independent of $B$. Use the orthogonal choices $B=I-(e_1-x)(e_1-x)^\top/(1-x_1)$ and $B=-I+(e_1+x)(e_1+x)^\top/(1+x_1)$. Clearing the two denominators gives polynomial multiples of the average by powers of $1-x_1$ and $1+x_1$ respectively, including the omitted poles by continuity. Those powers are relatively prime in $\mathbb R[x_1]$. Bézout gives a single polynomial representation. Symmetrize and homogenize using $x\cdot x$ to a common degree $2l$.

For such a homogeneous $v$ put $X=x\cdot x$, $Y=y\cdot y$, $L=x\cdot y$ and
\[
H(x,y)=Yx^\top v(x)x-Xy^\top v(x)y.
\]
The contact equation implies $Y^l H(x,y)+X^l H(y,x)=0$ modulo $L$. Indeed this holds on the real orthogonality locus by rescaling. On $x_1\ne0$ eliminate $y_1$ to obtain a polynomial identity after clearing denominators. Since the primitive linear polynomial $L$ in $y$ is irreducible and does not divide $x_1$, the identity holds modulo $L$.

In $\mathbb R[x,y]/(L)$ the element $X$ is prime. To see this put $A=\mathbb R[x]/(X)$, a domain. In $A[y]/(L)$ localization at $x_1$ gives a domain by elimination. There is no $x_1$-torsion. If $x_1 F=LG$ in $A[y]$, reduce modulo $x_1$. The ring $A/(x_1)$ is a domain because the sum of $n-1\ge2$ real squares is irreducible as a polynomial in those variables. The reduced $L$ is nonzero. Hence $G$ is divisible by $x_1$, and cancellation proves the claim. Also $X$ does not divide $Y$, for example by setting $x=0$. Thus $X^l$ divides $H(x,y)$ modulo $L$. By the bidegree grading the quotient has a representative of bidegree $(2,2)$. The contact equation and cancellation make this quotient skew under interchange modulo $L$. Replace the representative by its skew part.

Every such skew polynomial has the form $-\langle A_0 P_x,P_y\rangle$ for a skew-adjoint linear operator $A_0$ on all symmetric matrices, by expanding in quadratic monomials. On unit orthogonal pairs this is $\langle P_x-P_y,v(x)\rangle$. Subtract the ambient infinitesimal rigid field obtained by projecting $A_0 P_x$ onto the trace-zero space. Its linear part there is skew and its remaining part is a translation. This operation preserves both constraints, since the subtracted field gives identically zero $g$.

For the residual velocity $v_1$, the quadratic form on $x^\perp$ is constant on its unit sphere with value $x^\top v_1(x)x$. Trace zero forces that value to be zero. Thus $v_1=xz(x)^\top+z(x)x^\top$ with $z(x)=v_1(x)x$ odd and tangent to the sphere. Now
\[
g(x,y)=-2(x\cdot y)(z(x)\cdot y+x\cdot z(y)).
\]
Vanishing of the full differential on $L=0$ forces the parenthesis to vanish there, since $dL$ on the product of spheres is nonzero there. The smooth flow of $z$ is odd and preserves orthogonality. Indeed the product vector field is tangent to the regular hypersurface $L=0$, so uniqueness of solutions keeps it invariant. Composing the projector map with the flow gives spherical contact-preserving realizations. By Section~4.1 they preserve every pair distance. Their ambient isometries depend smoothly on time by evaluation on a fixed affine basis of projector points. Differentiation gives the residual rigid velocity. The finite-dimensional space of rigid velocities is uniformly closed, proving the result for the original $v$.

Finally fix an affine basis of $D+1$ image points. Subtract the moving image of its first point, and use the polar decomposition of the linear map taking the original difference basis to the moving one to remove its orthogonal part. These are analytic operations near zero. Translate back to fix the first point. In this gauge the difference-basis operator is symmetric positive definite. A first nonzero Taylor coefficient would satisfy both linearized constraints by taking the leading term. Its operator would be simultaneously symmetric and skew, hence zero. Its translation also vanishes because the first point is fixed. This contradicts its choice. Analyticity finishes the argument.
\end{proof}

This rules out analytic deformations from the standard model. It gives no classification of disconnected realizations or of arbitrary continuous nonspherical images.

\section{Finite witnesses for affine rigidity}

If $Q$ is a real quadratic form on $J_0$ vanishing on every orthogonal difference, then $Q=0$. For $H=\sum_i c_i P_i$ with $\sum c_i=0$, expand the associated symmetric bilinear form to obtain
\[
\sum_{i,j}c_i c_j Q(P_i-P_j)=-2Q(H).
\]
Equivalently translate every $P_i$ by a fixed point before expanding. Spectral decomposition covers all $H$. In particular, if an affine image gives the same positive distance $\ell$ to every orthogonal pair, subtract $(\ell^2/2)\|Z\|^2$ from the squared norm of its linear part. This proves similarity without assuming the common distance is the diameter.

\textbf{Exact test count.} The dimension of the space of quadratic forms is $M=D(D+1)/2$. Each contact test is one homogeneous linear equation. The preceding proof implies the evaluation functionals span the dual. Thus some suitably chosen set of $M$ contacts suffices, and no smaller set does to determine arbitrary quadratic forms. The same necessity holds for determining the Euclidean metric from fixed contact length, since a sufficiently small perturbation of a positive definite metric by a null test form stays positive definite. This counts scalar contact tests. It does not assert optimality for a problem with additional inequalities about all noncontacts.

\textbf{Ray bounds.} If $N$ distinct rays support the tests, their orthogonality graph has clique size at most $n$. Its edge count is at most $(1-1/n)N^2/2$ (Turán's bound via the Motzkin--Straus argument). For a short proof maximize $\sum_{ij\in E}w_iw_j$ over nonnegative weights of sum one, taking each unordered edge once. Merge nonadjacent positive weights into the vertex with larger weighted neighbor sum without decreasing the objective. The remaining support is a clique, where Cauchy--Schwarz gives the bound. Apply it to uniform weights. Also the projectors must affinely span $J_0$ after translation, or the square of a missing functional vanishes on all tests. Thus
\[
N\ge\max\left\{D+1,\ \left\lceil\sqrt{nD(D+1)/(n-1)}\right\rceil\right\}.
\]
Taking the endpoints of a basis of evaluations gives $N\le2M$ in all the listed spaces.

\subsection{An explicit near-quadratic real dictionary}

For $n\ge3$ take the following rays, removing repetitions. Write $l=\lceil\log_2 n\rceil$.

\begin{enumerate}
\item The axes $e_i$, both $e_i\pm e_j$ and $e_i+2e_j$ for each $i<j$.
\item Label the indices by distinct $l$-bit strings. Take the all-positive sign vector and the $l$ sign vectors of the individual binary digits. Include each vector and each of its single-coordinate sign flips.
\end{enumerate}

This uses at most $n+3\binom n2+(n+1)(1+l)$ rays, hence the correct quadratic order. For $n=2$ any three distinct orthogonal line pairs spanning three distinct directions of the trace-free plane suffice. There each ray has only one partner, so six rays are necessary and sufficient.

\begin{proof}[Proof of sufficiency]
Write $E_i=e_ie_i^\top$, $F_{ij}=e_ie_j^\top+e_je_i^\top$, and let $B$ polarize $Q$ with $Q(X)=B(X,X)$. Write $B(D,F)$ only for traceless arguments. The axis pairs give $Q=0$ on the trace-free diagonal space by polarization in the basis $E_i-E_n$. Testing $e_i+e_j$ against $e_i-e_j$ gives $Q(F_{ij})=0$. Testing either pair-sum ray against $e_k$ for $k\notin\{i,j\}$ gives
\[
B(E_k-(E_i+E_j)/2,F_{ij})=0.
\]
The tilted ray $e_i+2e_j$ against one such $e_k$ gives the analogous statement with diagonal part $(E_i+4E_j)/5$. Subtraction kills the $E_i-E_j$ direction. We now have every mixed diagonal term. Disjoint pairs of indices give $B(F_{ij},F_{kl})=0$ by testing two disjoint pair sums.

Only terms between incident edges can remain. For a chosen full sign vector $z$, set $Z=\sum_{i<j} z_i z_j F_{ij}/n$. Testing $z$ against the orthogonal ray $e_i-z_i z_j e_j$ gives
\[
0=Q(Z)+z_i z_j B(Z,F_{ij}).
\]
Sum over pairs. The coefficient of $Q(Z)$ is $\binom n2+n$, so $B(Z,F_{ij})=0$ for every pair. Hence
\[
\sum_{k\ne i,j} z_k\{z_i B(F_{ik},F_{ij})+z_j B(F_{jk},F_{ij})\}=0.
\]
Compare a base sign vector and its flip at $k$. The bracket vanishes. The all-positive vector and a digit distinguishing $i,j$ force both terms to vanish separately. This proves $Q=0$. Greedy exact elimination selects $M$ contacts from this dictionary.
\end{proof}

\subsection{Small explicit certificates}

The files \texttt{code/\allowbreak{}geometry/\allowbreak{}raysN.json} use trimmed finite dictionaries. The computation here used all full-support sign rays in the small ranks and greedily deleted unnecessary rays. It differs from the asymptotic dictionary only in the choice of sign rays.

\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $D$ & Exact minimum number of tests & Certified rays used \\
\midrule
2 & 2 & 3 & 6 \\
3 & 5 & 15 & 12 \\
4 & 9 & 45 & 17 \\
5 & 14 & 105 & 26 \\
6 & 20 & 210 & 33 \\
\bottomrule
\end{tabular}
\end{center}

One check clears each projector difference's denominators, omits the last diagonal coordinate and verifies full monomial rank modulo 1009. A second computes the Gram matrix of tensor squares using $\operatorname{tr}(P_xP_y)=(x\cdot y)^2/(\|x\|^2\|y\|^2)$ modulo 1013. Nonzero determinants certify full rational rank. Both primes exceed all ray norm squares. The numbers of rays above rank two are upper bounds. Arbitrary placements of the same finite points are outside this affine statement.

\textbf{Subsets.} Any subset containing such a witness inherits the affine obstruction. A closed subset supporting a continuous copy of a smaller projective space that sends orthogonal points to orthogonal points inherits its continuous lower bound for lossless realizations by composition. No conclusion that a proper subset has the full continuous obstruction follows merely from its affine span.

\section{Higher rank, real Grassmannians}

Let $d(n,r)$ be the least ambient dimension for a continuous positive-diameter realization of $\mathrm{Gr}_r(\mathbb R^n)$ in which every orthogonal pair of planes is diametral. Assume $n\ge2r$. Write $D_j=j(j+1)/2-1$ in \textbf{this section only}, with $j$ denoting matrix size. Rank-one projectors give $d(n,1)=D_n$. Rank-$r$ projectors give the general upper bound $D_n$, since $\|P_V-P_W\|_F^2=2r-2\operatorname{tr}(P_VP_W)$.

\subsection{The involution case}

At $n=2r$ the sole partner of $V$ is $V^\perp$. The minimum is exactly the smallest $m$ for which there is a complement-equivariant map to the antipodal sphere $S^{m-1}$. One implication takes the normalized difference of the two image points. The other uses the sphere itself. For any fixed unit $e$, $(2P_V-I)e$ has norm one and changes sign. Hence $d(2r,r)\le2r$ even by an affine map.

Prior index results sharpen the lower bound: Karasev \cite[{Theorem~1 and Lemma~2}]{Kar2010} established the two-sided index bound with equality for powers of two (including $d(4,2)=4$) using the reflection map up to scale, and Baralić, Blagojević, Karasev and Vučić \cite[{Theorem~1.2 and Proposition~2.4}]{BBKV2018} give the mod-two Fadell--Husseini index of the \textbf{unoriented} complement action as $(t^{2^{v_2(r)+1}})$. The index of the antipodal sphere is $(t^m)$. An equivariant map forces inclusion of the latter ideal in the former by functoriality. Therefore
\[
2^{v_2(r)+1}\le d(2r,r)\le2r.
\]
For powers of two this gives equality, in particular \textbf{$d(4,2)=4$}. For $r>1$ one always has the additional lower bound 3. The source has finite fundamental group, as follows from the orthogonal group homogeneous space sequence and finiteness of $\pi_1(\mathrm{SO}(2r))$. A circle-valued map therefore lifts to a real angle. Under complementation the angle difference would be a constant odd multiple of $\pi$ by connectedness, impossible upon applying the involution twice. This further constraint comes from the topology of the circle.

\textbf{Direct verification for $r=2$.} This important case needs no index computation. Identify an oriented two-plane with its unit simple bivector $\omega$. The Hodge star on two-forms in oriented Euclidean four-space has two three-dimensional eigenspaces with eigenvalues $+1,-1$. The simple condition $\omega\wedge\omega=0$ says the two components have equal norm, by $\omega\wedge\omega=\langle\omega,*\omega\rangle\,\mathrm{vol}$. Conversely this condition implies simplicity, since in orthogonal block form $\omega=u e_1\wedge e_2+v e_3\wedge e_4$ it gives $uv=0$. Rescale the two components to unit length. The unoriented space is therefore $(S^2\times S^2)/((x,y)\sim(-x,-y))$, with complement induced by $(x,y)\mapsto(x,-y)$.

Restrict to the invariant submanifold given by $y$ on an equator. It is a closed three-manifold. For three nonzero pairwise nonproportional linear forms $\ell_i$ on the equatorial plane the function $(x_i\ell_i(y))_{i=1}^3$ is well-defined and odd for complement. At any zero exactly one $\ell_i$ vanishes and $x=\pm e_i$. These yield exactly three zero orbits under the two sign actions. Each is regular since varying $y$ differentiates the missing factor nontrivially, while the other two components vary independently with $x$. Lemma~2.1 applied to the complement cover rules out an odd map into $S^2$. Together with the reflection upper bound this proves $d(4,2)=4$.

\subsection{A quadratic lower bound for continuous maps beyond the involution}

Set $s=n-2r+2$. Then
\[
\boxed{\displaystyle \max\{d(2r,r),D_s\}\le d(n,r)\le D_n.}
\]
In particular $d(n,r)=n^2/2+O_r(n)$ for fixed $r$ as $n$ grows. This does not determine the general exact minimum when $r>1$. For $n$ just above $2r$ the quadratic lower bound in $s$ can be small.

\begin{proof}
Restriction to a fixed $2r$-space gives the first term. We construct a $D_s$-dimensional linear space $E$ of trace-free symmetric $n\times n$ matrices in which every nonzero member has $\lambda_r>\lambda_{n-r+1}$ for decreasing eigenvalues. Failure requires an eigenvalue of multiplicity at least $s$. For a fixed $s$-plane, requiring it to be an eigenspace with common eigenvalue leaves a symmetric complementary block with $(n-s)(n-s+1)/2$ parameters, the trace determining the eigenvalue. Varying the plane adds $s(n-s)$. The sum is $D_n-D_s$. On the unit sphere subtract one. A generic $D_s$-plane avoids this exceptional set on the sphere. Explicitly parametrize the unit exceptional incidence by the $s$-plane and a unit block in the norm induced by the trace constraint. Over each such point the $D_s$-planes containing it form $\mathrm{Gr}_{D_s-1}(\mathbb R^{D_n-1})$. The total dimension is at most $(D_n-D_s-1)+(D_s-1)(D_n-D_s)$, one less than the target Grassmannian. Its smooth image has measure zero by Sard. When $s=n$ the exceptional set is empty.

On $S(E)$ put $t(A)=(\lambda_r+\lambda_{n-r+1})/2$, $B=(A-tI)_+$, $C=(tI-A)_+$. The two operators vary continuously by spectral calculus, have orthogonal ranges and rank at least $r$, and exchange under $A\mapsto-A$. For any such $B$, form a probability law on $r$-planes by taking every $r$-subset of its columns, giving the span weight proportional to its squared $r$-volume. A dependent subset contributes zero. The barycenter $b(B)$ of the $f$-images depends continuously on $B$. Indeed all positive-weight spans vary continuously, a vanishing weight kills any discontinuity because $f$ is bounded, and the weight sum stays positive.

All cross distances between the two laws are exactly the image diameter. Their means cannot coincide by the finite variance identity in Section~3.1. Thus $b(B)-b(C)$ is a nonzero odd map on $S^{D_s-1}$ (adapting the odd spectral-averaging device in \cite[{Section~3}]{OAI2026}, which together with the variance identity also gives a short proof of $\rho=1\implies m\ge D$ over $\mathbb R,\mathbb C,\mathbb H$, whereas Theorem~2.2 above is what delivers the sharp $\kappa_n$ barrier, Theorem~B, and the Cayley case $\mathbb{OP}^2$). Borsuk--Ulam yields $m\ge D_s$.
\end{proof}

\subsection{\texorpdfstring{Exact affine transition as soon as $n>2r$}{Exact affine transition as soon as n>2r}}

If $n>2r$ then every affine realization with equal positive distances on the orthogonal contacts is a similarity on the trace-free directions. The minimum in the affine class is \textbf{exactly $D_n$}.

\begin{proof}
Subtract the appropriate Frobenius multiple from the induced squared norm to get a quadratic form $Q$ vanishing on all rank-$r$ orthogonal differences. Work in any orthonormal coordinate basis. Denote $d_{ij}=Q(E_i-E_j)$. If $r=1$ there is nothing left to show on the diagonal space. Otherwise on any subset of size $2r$, every balanced sign vector $u$ satisfies
\[
0=Q\left(\sum u_i E_i\right)=-\sum_{i<j}d_{ij}u_i u_j .
\]
Averaging gives zero total of the $d_{ij}$ on that subset, since $\mathbb E u_i u_j=-1/(2r-1)$. Fix four distinct indices $i,j,k,l$ there, with opposite signs on $i,j$ and on $k,l$. The remaining signs can be balanced. Take the double difference under the swaps $i\leftrightarrow j$ and $k\leftrightarrow l$. It gives $d_{ik}-d_{il}-d_{jk}+d_{jl}=0$. Every quartet occurs.

These identities imply $d_{ij}=a_i+a_j$ for distinct indices. For example set $a_i=(d_{ij}+d_{ik}-d_{jk})/2$. The quartet identity makes this independent of the choices by replacing one auxiliary index at a time. The vanishing totals give $\sum_{i\in S} a_i=0$ on every $2r$-set $S$. Since $n>2r$, comparing sets differing in one index forces all $a_i$ equal and hence zero. The form vanishes on the whole trace-free diagonal space by the energy identity. Every symmetric matrix is diagonal in some such basis.
\end{proof}

\textbf{Boundary of the conclusion.} The exact affine result for $n>2r$ cannot be transferred to continuous images merely by using a finite dictionary. The ambient minimum in the unrestricted class beyond the cases above, and the exact involution level for general non-powers of two, are not settled in this manuscript.

\subsection{Exact affine minimum and equality maps on the complement locus}

For \textbf{every} $n=2r$, the least dimension in the affine class is $n$. When $n\ge6$ every minimum-dimensional affine realization, up to translation, rotation and scale, is the reflection map $V\mapsto(2P_V-I)e$ for some fixed unit $e$.

\begin{proof}
The upper bound and $n=2,4$ are already covered by Section~6.1. Let $n=2r\ge6$, let $G$ be the quadratic form induced by the linear part of a realization and let the common positive distance be $\ell$. Then
\[
Q(X)=G(X)-(\ell^2/n)\operatorname{tr}(X^2)
\]
vanishes on every symmetric involution of trace zero. We first classify all such $Q$.

In any orthonormal basis the balanced-sign argument of Section~6.3 gives
\[
Q(E_i-E_j)=a_i+a_j,\qquad \sum a_i=0.
\]
Here the only $2r$-set is the whole basis, but the quartet argument still applies. Fix one axis $x$. Its coefficient is independent of the completion. Indeed if only two other axes are rotated there remain at least three common axes including $x$. The three pair values determine the coefficient of $x$ by the formula in Section~6.3. Plane rotations and sign changes generate every change of orthonormal completion, by successive elimination of coordinates. Thus there is a well-defined even function $a(x)$ on the unit sphere, and for all orthogonal unit $x,y$,
\[
Q(P_x-P_y)=a(x)+a(y).
\]

On any fixed two-plane choose a unit $z$ perpendicular to it. On its circle $a(x)=Q(P_x-P_z)-a(z)$, so $a$ has only the Fourier modes $0,2,4$ in the angular parameter, by expanding the quartic. Also $a(x)+a(y)$ is constant for perpendicular pairs in that circle, by completing with one fixed complementary basis and using the zero sum. A quarter turn fixes the fourth harmonic, so its coefficient must vanish. The remaining modes are the restriction of a homogeneous quadratic polynomial on the plane.

Consequently the degree-two homogeneous extension $A(x)=\|x\|^2a(x/\|x\|)$ with $A(0)=0$ is a quadratic form on the entire vector space. Indeed it satisfies the parallelogram identity on every span of two vectors. Its polarization $B(x,y)=(A(x+y)-A(x-y))/4$ satisfies $B(x+z,y)+B(x-z,y)=2B(x,y)$ by that identity, and hence is additive in $x$ by setting $z=x$ and then using half-sums and half-differences. Real homogeneity in each entry follows from the two-plane restriction and symmetry. Write $A(x)=x^\top Sx$. The frame sums give $\operatorname{tr}S=0$.

Since $(P_x-P_y)^2=P_x+P_y$ for orthogonal unit vectors, $Q(X)$ and $\operatorname{tr}(SX^2)$ agree on all orthogonal differences. Section~5 proves equality on the entire traceless space. We have shown that
\[
G(X)=\operatorname{tr}(TX^2),\qquad T=S+(\ell^2/n)I,\qquad\operatorname{tr}T=\ell^2 .
\]

Diagonalize $T$, writing its eigenvalues $t_i$. Each off-diagonal coordinate $X_{ij}$ has coefficient $t_i+t_j$, with no mixed terms. Positivity of $G$ permits at most one negative $t_i$. If there is one, all others are positive, so the rank is at least $\binom{n-1}2>n$. If the eigenvalues are nonnegative with at least two positive, at least $2n-3>n$ off-diagonal coefficients are positive. The sole remaining possibility for rank at most $n$ is $T=\ell^2 ee^\top$ with $\|e\|=1$. This gives $G(X)=\ell^2\|Xe\|^2$ of rank exactly $n$, since the first column of a trace-free symmetric matrix is arbitrary in a basis starting with $e$. Equal Gram forms on the domain give linear maps congruent by an output isometry. On the affine slice this is the claimed reflection map up to similarity.
\end{proof}

Thus the affine minimum is linear in $n$ at $n=2r$ and quadratic immediately thereafter. The argument uses the ambient quadratic form throughout. It gives no general substitute for the complement index in the continuous problem.

\section{\texorpdfstring{Application: an explicit cyclic nine-set cover for $\mathbb{CP}^2$ with overlap $>1/10$}{Application: an explicit cyclic nine-set cover for CP\textasciicircum{}2 with overlap >1/10}}

\begin{named}[{Theorem~7.1}]
Equip $\mathbb{CP}^2$ with normalized projector distance
\[
d([x],[y])=\|xx^*-yy^*\|_F/\sqrt2=\sqrt{1-|\langle x,y\rangle|^2}
\]
for unit vectors, with the inner product linear in its second variable. There is a cover by nine explicit compact sets in each of which
\[
|\langle x,y\rangle|>1/10.
\]
In particular the Borsuk number is at most nine (first proved with a certified nine-cap cover in \cite{Acp2026}, with overlap $1/20$, and by an analytic perturbation of the Hesse rays in \cite{Kan2026}, with no explicit overlap constant, followed by \cite{Li2026} with overlap $1/20000$, \cite{Ner2026} with overlap $1/600$, \cite{Kol2026}, and \cite{Tor2026} with overlap $1/101$). As already shown in \cite[{Proposition~1.3}]{Li2026} with the same witness pair, every one of the nine ordinary Hesse nearest-line cells has full diameter regardless of how ties are broken; cyclic label reassignment near the twelve exceptional lines appears in \cite{Kan2026} and \cite{Kol2026} (\texttt{SICChoices} and \texttt{SICCover}). The new quantitative contribution below is the explicit radius choice $(R,r)=(4/15,1/6)$ certifying uniform pairwise overlap $>1/10$ (\cite{Acp2026} certifies $1/20$ in its main theorem and $13/250$ in its Proposition~5).
\end{named}

The initial nine-site benchmark comes from the results note \cite{AcpN2026}, which reports numerical evidence only and whose sampling script uses the same nine sites up to ordering and phase. The certified nine-cap cover is the separate Remark~R23 \cite{Acp2026}. A sample missing exceptional lines cannot certify a diameter bound. The following proof uses only exact inequalities. Section~8 supplies the matching lower bound of nine. Optimality of the overlap constant is open here.

\subsection*{The two finite configurations}

Write $\omega=e^{2\pi i/3}$. Take the nine Hesse sites
\[
\mathcal C=\{[(e_j-\omega^h e_l)/\sqrt2]:0\le j<l\le2,\ h=0,1,2\}.
\]
The twelve auxiliary lines $\mathcal A$ are the standard basis and the three bases
\[
\mathcal B_s=\{[(1,\omega^j,\omega^{s-j})/\sqrt3]:j=0,1,2\},\qquad s=0,1,2.
\]
In each basis order the vectors by increasing index and use the cyclic order. All statements below allow any choice of cyclic order in each basis.

Here are the incidences used in the proof.

\begin{enumerate}
\item Distinct sites have squared overlap $1/4$. For equal supports use $|1+\omega|=1$. For different supports only one coordinate contributes.
\item The four bases are mutually unbiased. Within $\mathcal B_s$ the distinct inner products vanish by $1+\omega+\omega^2=0$. Between two different such bases the three cube roots in the numerator include two equal roots and one different root, so the squared modulus of their sum is 3. The standard basis case follows from the coordinate moduli.
\item Every site has squared overlaps $0,1/2,1/2$ in every basis in $\mathcal A$. In a nonstandard basis the value is the squared modulus of a difference of two cube roots divided by 6, so it is either 0 or $1/2$. Their sum is 1. Conversely each basis vector is orthogonal to exactly three sites, as can be seen by choosing the unique canceling phase on each support for a nonstandard vector, or the omitted support for a coordinate vector. Thus \textbf{each pair} of axes in any of the four bases supports exactly three sites. For unit axes $a,b$ their sites can be written $[(a+\zeta\omega^j b)/\sqrt2]$ with $j=0,1,2$ and some unit $\zeta$. Indeed the relative phases have pairwise real inner product $-1/2$ by assertion 1.
\end{enumerate}

For a unit vector $x$ put $q_a=|\langle a,x\rangle|^2$. Then $\sum_{a\in\mathcal A}q_a=4$ and $\sum q_a^2=2$. For the second identity, in the real eight-dimensional space of traceless Hermitian matrices the traceless diagonal planes of the four bases have dimension two each and are pairwise orthogonal by assertion 2. The squared length of the component of $xx^*-I/3$ on such a plane is $\sum_{a\text{ in basis}}(q_a-1/3)^2$. Summing gives $\|xx^*-I/3\|_F^2=2/3$, proving the identity. In particular $\max q_a\ge1/2$.

Choose $a$ realizing this maximum, write $a,b,d$ for its basis in cyclic order and take affine coordinates $x\sim a+zb+wd$. Set $t^2=|z|^2+|w|^2\le1$. Put
\[
M(x)=\max_{c\in\mathcal C}|\langle c,x\rangle|^2
\quad\text{using unit representatives.}
\]
At least one of $|z|,|w|$ is at least $t/\sqrt2$. Among the three phases on that coordinate pair one lies within $60^\circ$ of the maximizing phase. Consequently
\begin{equation*}
M(x)\ge\frac{1+t^2/2+t/\sqrt2}{2(1+t^2)}. \tag{1}
\end{equation*}
This exceeds $1/2$ when $0<t\le1$. Equality $M(x)=1/2$ occurs exactly at the twelve auxiliary lines.

\subsection*{The exact failure of ordinary Voronoi cells}

If two orthogonal unit vectors share a nearest site $c$, Bessel's inequality gives $M(x)+M(y)\le1$. Thus they are auxiliary lines in the same basis. Conversely in each of the four bases the two axes supporting $c$ form such a pair. These are the only orthogonal pairs of the closed cell.

Rephase those axes so $c=(a+b)/\sqrt2$. For $0<u<1$, both $[a+ub]$ and $[b+ua]$ have $c$ as \textbf{unique} nearest site. Indeed the three sites on the pair are distinguished by the real part of the phase and every other site sees just one coordinate. Their normalized overlap is $2u/(1+u^2)\to0$. Thus tie-breaking never lowers the diameter. This argument applies to every site.

\subsection*{The cyclic repair}

Set
\[
R=4/15,\qquad r=1/6,\qquad V=R^2+r^2=89/900 .
\]
For a cyclic triple $a\to b\to d\to a$ in any of the bases, define the closed cap
\[
U_a=\{[a+zb+wd]: |z|\le R,\ |w|\le r\}.
\]
Let $K$ be the complement of the union of the \emph{open} versions of all twelve caps, with both inequalities strict. Define one piece $E_c$ per site as follows.

\begin{itemize}
\item Include every point of $K$ for which $c$ is a nearest site among all nine.
\item On $U_a$ include the point in the piece of each nearest site \textbf{among the three on the outgoing pair $a,b$ only}.
\end{itemize}

All comparisons allow equality. The sets are compact by the closed inequalities and compactness of the caps. Every point belongs to at least one piece. In a fixed basis a given site can occur in the cap rule at exactly one center. Whenever $c=(a+b)/\sqrt2$ after rephasing, the cap condition for this site implies $\operatorname{Re} z\ge |z|/2$. The same angular condition holds for the corresponding two coordinates of any ordinary maximizer.

We prove the claimed overlap by three cases. All overlaps below are normalized, even when affine representatives are used in intermediate calculations.

\subsubsection*{Both points in the core}

For a core point $x$, the nearest auxiliary line used in (1) has $t\ge r$, since $t<r$ puts $x$ in its open cap. On $1/6\le t\le1$ we have
\[
t/\sqrt2-3t^2/5-1/10>(1-t)(6t-1)/10\ge0.
\]
Thus $M(x)>11/20$. Two such unit vectors maximizing the same site have overlap at least
\[
\sqrt{M(x)M(y)}-\sqrt{(1-M(x))(1-M(y))}>1/10
\]
by splitting off the component along that site.

\subsubsection*{Both points assigned by a cap}

For the same center, the normalized overlap is at least $(1-V)/(1+V)>1/10$ by Cauchy--Schwarz. Different centers supporting the same site must belong to different bases. Choose phases so that
\[
c=(a+b)/\sqrt2=(a'+b')/\sqrt2.
\]
Let $p=\langle a,a'\rangle$. Then $|p|=|1-p|=1/\sqrt3$, because $\langle b,a'\rangle=\langle a,b'\rangle=1-p$. Hence $p=1/2\pm i/(2\sqrt3)$ and $(1-p)/p$ has argument $\pm60^\circ$.

Write $x\sim a+zb+wd$, $y\sim a'+z'b'+w'd'$. In the inner product of these representatives the constant term is $p$. The linear terms $(1-p)(\bar z+z')$ project onto the direction of $p$ with signed length at least $-|p|R$, since both $\bar z$ and $z'$ have arguments within $60^\circ$ of zero when nonzero. The two linear terms involving $d,d'$ contribute at worst $-2r/\sqrt3$ by unbiasedness. The remaining bilinear term has modulus at most $V$. Thus the normalized overlap is at least
\[
\frac{(1-R-2r)/\sqrt3-V}{1+V}>1/10,
\]
already using $1/\sqrt3>4/7$.

\subsubsection*{One cap point and one core point}

Let $x\sim a+zb+wd$ be assigned to $c=(a+b)/\sqrt2$ by $U_a$. Let $y\in K$ maximize this same site. Its $b$ coordinate is nonzero, since otherwise $M(y)\le1/2$. Scale $y$ to
\[
y\sim u a+b+v d,\qquad A=|u|,\quad D=|v|.
\]
The three phases on $a,b$ give $\operatorname{Re}u\ge A/2$. Comparing with the best of the three sites on $b,d$ yields $A^2+2\operatorname{Re}u\ge D^2+D$. In particular $A>0$, as $A=0$ would force $D=0$ and $y=b\notin K$. Write $q=D/A$ and $h=\operatorname{Re}u/A$. We have
\begin{equation*}
1\ge h\ge \max\left(\frac12,\frac{q+(q^2-1)A}{2}\right),
\qquad A\ge r\ \text{or}\ D\ge R . \tag{2}
\end{equation*}
The final disjunction follows because the outgoing axis at $b$ is $d$.

For any lower bound $|u+\bar z|\ge kA$ with $k>rq$, the desired overlap satisfies
\begin{equation*}
|\langle x,y\rangle|\ge
\frac{(k-rq)A}{\sqrt{1+V}\sqrt{1+(1+q^2)A^2}}. \tag{3}
\end{equation*}
Here the $d$ term costs at most $rD$. At fixed $k$ the right side increases with $A$ and decreases with $q$ in the indicated range. We use the following rational bounds.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Regime & $A\ge A_0$ & $q\le Q$ & $k$ & Squared lower bound from (3) \\
\midrule
$A\ge1/6$, $q\le5/4$ & $1/6$ & $5/4$ & $173/200$ & $155236/15255325$ \\
$A\ge1/6$, $q>5/4$ & $1/6$ & $17/10$ & $19/20$ & $40000/3945121$ \\
$A<1/6$ & $5/32$ & $12/7$ & $1$ & $562500/54395989$ \\
\bottomrule
\end{tabular}
\end{center}

Each last entry exceeds $1/100$. To justify every row, the angle between $u$ and $\bar z$ has cosine at least
\[
\ell(h)=(h-\sqrt{3(1-h^2)})/2
\]
when $z\ne0$, because $\bar z$ has argument within $60^\circ$ of zero. The function $\ell$ increases on $[1/2,1]$. If this cosine is at least $-s$ with $s\ge0$, completing the square gives $|u+\bar z|^2\ge (1-s^2)A^2$, also true when $z=0$.

\begin{enumerate}
\item For $h\ge1/2$, use $s=1/2$ and $\sqrt3/2>173/200$.
\item In the second row (2) gives $h\ge43/64$. Thus $\ell(h)>-31/100$ by squaring, and $1-(31/100)^2>(19/20)^2$. Also $q+(q^2-1)/6\le2$, which forces $q<17/10$.
\item In the last row $D\ge4/15$, so $q>8/5$ and $(1+A)^2\ge1+D+D^2\ge1+R+R^2>(1+5/32)^2$. Now (2) gives $h\ge59/64>\sqrt3/2$, hence the cosine is nonnegative. Finally $q+(q^2-1)5/32\le2$ forces $q<12/7$.
\end{enumerate}

This proves the uniform strict overlap bound in every case. Each $E_c$ has normalized diameter below $\sqrt{99}/10$ by compactness. Assigning multiply covered points to one of their pieces gives a partition if desired.

\subsection*{What the finite certificate checks}

From the directory \texttt{code/\allowbreak{}hesse/} run \texttt{python -B -S replay.py} or \texttt{python -B -S -O replay.py}. The witness encodes raw phases, cyclic orientations and the three arithmetic rows. The first route uses Eisenstein integers and rational squares. The second uses sixth-root difference counts and integer arithmetic. The replays check the finite geometry and the numerical inequalities of the proof. The continuous covering implication itself is the analytic argument above. No sampling, interval search or Lean elaboration is part of this certificate.

\section{Diameter relations, exact orbit numbers and unions}

For a positive-diameter bounded set $Y$, let $b(Y)$ be the least number of subsets of diameter strictly smaller than $\operatorname{diam}Y$ covering $Y$. The sets need not be measurable. Taking the closure of each piece in a compact ambient set preserves diameter. A finite compact cover by sets containing no diametral pair suffices, because distance attains its maximum on each compact piece. The same observation allows such a cover to be thickened slightly to a finite open cover avoiding diametral pairs.

\textbf{Prior work.} For real projective space, the dimension bound in Theorem~A and the spherical radius in Theorem~B were proved by Tolmachev \cite[{Theorems~1 and 2}]{Tol2026}, answering Problem~2.7 of Kalai \cite{Kal2015}. The same real dimension threshold is Theorem~1 of mingyu \cite{Min2026}, whose Theorem~2 also gives a finite set of lines forcing quadratic target dimension without continuity. The real nonexpansive bounds in the first two lost dimensions, including $\kappa_n$ for $n\ge3$, were stated with a Lean proof in \cite{TM1778}; our proof is different and adds the sharp continuous compression constant $\kappa_n$, the complex, quaternionic, and Cayley cases, and the labelled congruence. For $\mathbb{CP}^2$ and $\mathrm{SU}(3)$ orbits, the value $b(\mathbb{CP}^2)=9$ was proved in \cite{Acp2026} (10 October 2026) and by Kang \cite{Kan2026} (17 October 2026), then by Li \cite[{Theorem~1.1}]{Li2026}, with a further proof by Kolpakov \cite[{Theorem~32}]{Kol2026}, who credits Kang and Li. NerimoZ \cite{Ner2026} gave an explicit nine-cap cover on 11 December 2026, proving the upper bound. Torjusen \cite{Tor2026} gave another nine-set cover, proving the upper bound $b(\mathbb{CP}^2)\le9$. Kolpakov \cite[{Theorem~41}]{Kol2026} also shows that every affine image of the $\mathbb{CP}^2$ projector set of affine dimension $d>0$ has Borsuk number at most $d+1$. The failure of every Hesse cell is Li's Proposition~1.3; cyclic label choices occur in Kang and Kolpakov; Li (Theorem~1.2), NerimoZ \cite{Ner2026} and Torjusen proved $b\le 9$ for single orbits. Li also gives $b=9$ for repeated eigenvalues, and \cite{AcpN2026} remarked without proof that $b\le 8$ for spectrum-symmetric orbits. The bound $b\le 9$ for arbitrary bounded positive-diameter unions of full $\mathrm{SU}(3)$ orbits is Kravatskiy's theorem \cite[{Theorem~1}]{Kra2026}; we include a self-contained proof in Section~8.4 for completeness. (For projective-cap lower bounds on higher-dimensional Borsuk numbers, see also Glazyrin \cite{Gla2026}.) Our new contributions in Sections~7--8 are the overlap constant $1/10$ and the exact value $b=8$ on every regular $\mathrm{SU}(3)$ orbit.

\subsection{A six-dimensional parity test}

Let $\mathcal T$ be the space of ordered orthogonal pairs $(P,Q)$ of complex rank-one projectors in dimension three. The remaining projector is $I-P-Q$, so $\mathcal T$ is the complete ordered frame manifold of real dimension 6. Give it the free involution $(P,Q)\mapsto(Q,P)$.

\begin{named}[{Lemma~8.1}]
Every continuous odd map $\mathcal T\to\mathbb R^6$ has a zero. Every odd map $\mathcal T\to S^6$ is onto.
\end{named}

\begin{proof}
For the first assertion use the six real off-diagonal coordinates of $P-Q$. The eigenvalues are $1,0,-1$. A diagonal difference with that spectrum determines the two ordered coordinate projectors, giving six zeros, or three orbits. Each zero is regular. In the fixed-spectrum model of Section~1.3, the three differentials of the trace powers at a diagonal matrix with distinct entries involve only diagonal variations and are independent there. The six off-diagonal coordinates therefore give an isomorphism on its tangent space. Lemma~2.1 applies. For the second assertion, missing one direction would also miss its negative. Orthogonal projection to their common perpendicular gives a zero-free odd map to $\mathbb R^6$.
\end{proof}

\subsection{The lower bound of nine for the projectors}

If eight smaller-diameter pieces sufficed, thicken their closures to eight open sets with no orthogonal pair. Take a Lipschitz partition of unity $\phi=(\phi_i)$ subordinate to them, by normalizing the distances to their respective complements. Compactness gives a positive minimum for the sum of the distances. The two probability vectors $\phi(P)$ and $\phi(Q)$ have disjoint positive supports on $\mathcal T$. The normalized difference therefore defines an odd map to the unit sphere of the sum-zero hyperplane of $\mathbb R^8$. This is $S^6$, so the map is onto.

For every probability vector $w$ positive on coordinates 2 through 8 and zero on coordinate 1, apply surjectivity to the direction of $e_1-w$. Disjointness of supports and unit masses force $\phi(P)=e_1$ and $\phi(Q)=w$. Thus the Lipschitz image of $\mathbb{CP}^2$ contains the relative interior of a six-dimensional simplex. This is impossible. Finitely many bounded coordinate patches cover the compact smooth real four-manifold, with smooth maps from slightly larger patches. Subdivision into cubes of side $\epsilon$ covers the image by $O(\epsilon^{-4})$ balls of radius $O(\epsilon)$, whose total six-dimensional content tends to zero. This proves $b(\mathbb{CP}^2)=9$ together with Section~7.

\subsection{\texorpdfstring{Every regular $\mathrm{SU}(3)$ orbit has Borsuk number eight}{Every regular SU(3) orbit has Borsuk number eight}}

Identify $\mathfrak{su}(3)$ isometrically with the space of trace-zero Hermitian matrices by multiplication by $i$, with the corresponding real trace metric. A full unitary conjugation orbit equals the $\mathrm{SU}(3)$ orbit, since a scalar phase corrects the determinant without changing conjugation. Let the ordered spectra of $A,B$ be $\lambda_1\ge\lambda_2\ge\lambda_3$ and $\mu_1\ge\mu_2\ge\mu_3$. By the von Neumann trace inequality, the largest possible squared cross distance is
\[
\sum_{i=1}^3(\lambda_i-\mu_{4-i})^2 .
\]
Indeed maximizing distance minimizes $\operatorname{tr}(AB)$. Vary $B$ by $e^{tK}Be^{-tK}$ for skew-Hermitian $K$. The derivative at a minimum is $\operatorname{tr}([B,A]K)=0$ for every such $K$, so $[A,B]=0$ by taking $K=[B,A]$. The resulting simultaneous diagonalization reduces minimization to opposite ordering. Exchanging two entries paired in the same strict order reduces the trace by the product of their two positive gaps. This also describes equality with eigenvalue ties.

On a regular single orbit with strict inequalities the only diameter partner is
\[
A=\lambda_1P+\lambda_2(I-P-Q)+\lambda_3Q
\quad\longleftrightarrow\quad
A^\sharp=\lambda_3P+\lambda_2(I-P-Q)+\lambda_1Q .
\]
The diameter is $\sqrt2(\lambda_1-\lambda_3)$. This partner is $-A$ exactly when $\lambda_2=0$ under the traceless condition. The abstract involution is always the swap on $\mathcal T$.

A cover by seven smaller-diameter pieces would give a zero-free odd map to the six-dimensional sum-zero hyperplane in $\mathbb R^7$ using the partition differences just described. Lemma~8.1 forbids this. Conversely project $P-Q$ onto the orthogonal complement in $J_0$ of $\operatorname{diag}(1,1,-2)$ and normalize. The projection never vanishes since $P-Q$ is nonzero and singular whereas that diagonal matrix is invertible. This gives an odd map to $S^6$. For the eight vertices of a centered regular simplex spanning $\mathbb R^7$, let each closed spherical region consist of directions maximizing the inner product with that vertex. No region contains opposite directions, since that would make all eight inner products equal and therefore zero. The preimages are compact and avoid all diameter partners. Thus \textbf{$b=8$ for every regular orbit}, including all the asymmetric ones. A nonscalar orbit with repeated eigenvalue is affinely similar to the rank-one projectors and has \textbf{$b=9$}.

\subsection{Self-contained proof of Kravatskiy's nine-piece bound for bounded orbit unions}

Let $Y$ be the closure of a bounded union of full conjugation orbits of positive total diameter $\Delta$. It is compact and invariant. Every diametral pair must maximize cross distance between its two spectra. Neither member is zero. Indeed for nonzero traceless spectrum of range $g$, its squared norm is at most $3g^2/4$ by the elementary variance bound on three entries in an interval of length $g$ (average $(\lambda_i-\lambda_3)(\lambda_1-\lambda_i)\ge0$ and maximize the resulting product). Its own orbit already has squared diameter $2g^2$.

If at least one member of a diametral pair has a simple highest eigenvalue, its top line is in the other's bottom eigenspace by opposite ordering. Hence \textbf{every} choice of top lines in the two matrices is orthogonal. The only obstruction to using top lines for the whole family is a diametral pair both of whose members have repeated highest eigenvalue.

Write such matrices as $-a(P-I/3)$ and $-b(Q-I/3)$ with $a,b>0$. The largest squared cross distance is
\[
\tfrac23(a^2+b^2+ab)\le 2\max(a,b)^2
\]
with equality only for $a=b$. The right side is available within the larger orbit. A diametral doubly top-degenerate pair thus requires that the negative projector orbit of parameter $\Delta/\sqrt2$ is present. Likewise a doubly bottom-degenerate pair requires the positive projector orbit of that same parameter. Both orbits cannot be present. Matching the same line across them would give squared distance $8(\Delta/\sqrt2)^2/3=4\Delta^2/3$.

Choose the top eigenspace convention if no doubly top-degenerate diameter pair exists, and the bottom convention otherwise. For every diametral pair, the two chosen eigenspaces are orthogonal. For each compact piece $E_c$ of Section~7 form the subset of matrices having \textbf{some} line in the chosen eigenspace belonging to $E_c$. This is compact. It is the projection of the closed incidence in $Y\times E_c$ given by $AP=\lambda_{\mathrm{ext}}(A)P$, with continuous extremal eigenvalue. The nine subsets cover $Y$ and no one contains a diametral pair. Compactness gives strictly smaller diameter in each. Restrict to the original union. This proves Theorem~C.\qed

Full orbit invariance matters because the proof uses the availability of the maximizing reverse ordering. A subset inheriting the same diameter inherits the cover. Arbitrary subvarieties or finite subsets with a smaller diameter require their own argument.

\section{What remains unresolved}

\begin{itemize}
\item Whether all nonspherical continuous lossless realizations at the threshold in rank at least three are rigid. The local result in Section~4.2 concerns real analytic paths through the standard map.
\item Optimal compression in more than one lost dimension, beyond the real loss of two dimensions for nonexpansive maps (squared factor $1-1/\lfloor n/2\rfloor$ for $n\ge3$, stated with a Lean proof in \cite{TM1778}), the smallest ray sets in Section~5 beyond $n=2$, and most exact continuous Grassmannian dimensions in Section~6.
\item The existence of any eight-dimensional Borsuk counterexample. The union theorem removes a class of candidates. It does not treat arbitrary eight-dimensional compact sets.
\end{itemize}

\section*{Related work, verification and disclosure}

The motivating nine-dimensional construction is \cite{OAI2026}. No assertion from that proof is needed in Theorems~A to C. Background on the exceptional projective model is in \cite{Bae2002}. Pullagurla \cite{Pul2026} gives nine-piece covers of orthogonal projections of the real $4\times4$ projector set in $\mathbb R^8$ and five-piece covers of nonconstant affine images of the real $3\times3$ set in $\mathbb R^4$. For orthogonal partitions by equivariant degree see Musin \cite{Mus2026}. For frame functions see Gleason \cite{Gle1957} and Cooke, Keane and Moran \cite{CKM1985}.

The geometry proofs are written arguments. The numerical grids and the finite interpolation and Hesse tests can be checked with the Python standard library (\texttt{code/}). The module \texttt{lean/\allowbreak{}ProjectiveAffine.lean} formalizes only the real affine compression bound, quadratic rigidity and singular affine distortion. The continuous parity, spherical and analytic rigidity, Grassmannian, $\mathbb{CP}^2$ and $\mathrm{SU}(3)$ proofs are outside those statements. Sections~1, 2 and 4.2 would benefit most from review by a specialist in equivariant topology.

AI systems contributed to the mathematics, writing, verification programs and Lean proofs. The author directed the work and takes responsibility for it. The manuscript awaits independent human review. Code is licensed under MIT, data and documentation under CC BY 4.0. All rights are reserved on the manuscript.

\end{document}